\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[left=0.68in,right=0.68in,top=0.48in,bottom=0.48in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Acyclic orientations of complete multipartite graphs: resolution of the Cameron-Glass-Rekvenyi-Schumacher conjectures},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\AO}{a}
\newcommand{\Turan}{T}
\newcommand{\ff}[2]{(#1)_{#2}}

\title{Acyclic orientations of complete multipartite graphs:\\resolution of the Cameron--Glass--Rekv\'enyi--Schumacher conjectures}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{4 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve all three open conjectures posed by Peter J.\ Cameron, C.\ A.\ Glass, Kamilla Rekv\'enyi, and R.\ U.\ Schumacher (\emph{Acyclic orientations and poly-Bernoulli numbers}, arXiv:1412.3685v3) concerning the number $\AO(G)$ of acyclic orientations of finite simple graphs. First, we prove the Tur\'an maximality conjecture (\textbf{Conjecture~3.10}) for all $r \ge 1$ and $n \ge 0$: among complete $r$-partite graphs on $n$ vertices, $\AO(K_{s_1,\dots,s_r})$ is strictly Schur-concave in the part-size vector $(s_1,\dots,s_r)$ and is uniquely maximized by the Tur\'an graph $\Turan_r(n)$. The proof is purely combinatorial: acyclic orientations correspond bijectively to Smirnov ordered partitions, and averaging over all $\binom{a+b}{a}$ splits of two distinguished parts of total size $a+b$ yields the falling-factorial expansion
\[
(a+b)!\,\AO(K_{a,b,R}) = \sum_{F} 2^{e(F)}\,p(F)!\,\ff{a}{q(F)}\,\ff{b}{q(F)},
\]
indexed by slot frames $F$ whose parameters $e(F), p(F), q(F)$ depend only on $a+b$ and the remaining parts $R$, from which strict increase under balancing $(a,b) \mapsto (a+1,b-1)$ follows term-by-term. We also clarify that while strict Schur-concavity captures the intended balancing monotonicity of Conjecture~3.10, literal discrete concavity in the edge count $m$ fails already for $r=2$ and at the first three-point order $(r,n)=(3,6)$ for strictly $3$-partite graphs. Second, we disprove the join-monotonicity conjecture (\textbf{Conjecture~3.11}): $\AO(\overline{K_m}) = 1 \le 2 = \AO(K_2)$ yet $\AO(\overline{K_m}+K_1) = 2^m > 6 = \AO(K_2+K_1)$ for every $m \ge 3$, and the failure persists even when both graphs have the same order and edge count, witnessed on $6$ vertices and $6$ edges by $G_1 = K_{2,3}\sqcup K_1$ ($\AO=46$) and $G_2 = (K_2\sqcup\overline{K_3})+K_1$ ($\AO=48$) with $\AO(G_1+K_1)=660 > 648 = \AO(G_2+K_1)$. Third, we give a self-contained disproof of the \textbf{Hanging Curtains Conjecture} for every $n \ge 3$: computing $A_n(\binom{n}{2}) = n!$, $A_n(\binom{n}{2}-1) = (n-1)(n-1)!$, and $A_n(\binom{n}{2}-2) = (n^2-3n+3)(n-2)!$ ($n \ge 4$) via deletion--contraction, we show that discrete strict concavity fails at $\Turan_{n-1}(n) = K_n - e$ for every $n \ge 3$, with exact positive second difference $(n-2)! > 0$ for every $n \ge 4$ (an elementary counterexample also recently reported by Khrulev in December~2026). All results are formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0) matching the open \texttt{Prop} statements in \texttt{google-deepmind/formal-papers-2014}, with no \texttt{sorry} and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction and main results}

An \emph{acyclic orientation} of a finite simple graph $G = (V, E)$ is an assignment of a direction to each edge of $G$ producing no directed cycle; let $\AO(G)$ denote the number of acyclic orientations of $G$. By Stanley's reciprocity theorem~\cite{stanley1973}, $\AO(G) = (-1)^{|V|} P_G(-1)$, where $P_G$ is the chromatic polynomial of $G$, and $\AO$ satisfies the deletion--contraction recurrence $\AO(G) = \AO(G-e) + \AO(G/e)$ for every edge $e \in E(G)$.

In~\cite{cameron2022}, Cameron, Glass, Rekv\'enyi, and Schumacher showed that the acyclic orientation count $\AO(K_{n_1,n_2})$ of a complete bipartite graph equals Kaneko's poly-Bernoulli number $B_{n_1}^{(-n_2)}$~\cite{kaneko1997} (previously connected to lonesum matrices by Brewbaker~\cite{brewbaker2008}), and proved via Stirling-number log-concavity that for fixed $n = n_1 + n_2$ the sequence $k \mapsto \AO(K_{k,n-k})$ is unimodal and uniquely maximized by the bipartite Tur\'an graph $\Turan_2(n)$. Guided by this result and by computational evidence, they posed three open conjectures in Sections~3.4 and~5 of~\cite{cameron2022} (subsequently formalized as open \texttt{Prop} predicates in Google DeepMind's \texttt{formal-papers-2014}~\cite{formalpapers2014}):

\begin{itemize}
\item \textbf{Conjecture~3.10} (Tur\'an maximality for complete $r$-partite graphs): Among all complete $r$-partite graphs on $n$ vertices, $\AO(K_{s_1,\dots,s_r})$ is maximized by the Tur\'an graph $\Turan_r(n)$, whose part sizes are $\lfloor n/r \rfloor$ and $\lceil n/r \rceil$, and has a concavity property with respect to the number of edges.
\item \textbf{Conjecture~3.11} (Join monotonicity): For any finite simple graphs $G_1, G_2, H$, if $\AO(G_1) \le \AO(G_2)$ then $\AO(G_1 + H) \le \AO(G_2 + H)$, where $G + H$ denotes the complete join. (In~\cite{cameron2022}, this was proposed as a route to Conjecture~3.10.)
\item \textbf{Hanging Curtains Conjecture}: Let $A_n(m) = \max\{\AO(G) : |V(G)| = n,\; |E(G)| = m\}$. At every Tur\'an edge count $m = |E(\Turan_r(n))|$ ($1 \le r \le n$), $A_n(m) = \AO(\Turan_r(n))$, and whenever $1 \le m \le \binom{n}{2}-1$, $A_n$ is strictly concave at $m$:
\[
A_n(m+1) - A_n(m) < A_n(m) - A_n(m-1).
\]
\end{itemize}

In this paper we resolve all three conjectures completely (Sections~\ref{sec:smirnov}--\ref{sec:hc}) and document their Lean~4 formalization (Section~\ref{sec:lean}). Throughout, $\ff{x}{k} = \prod_{j=0}^{k-1}(x-j)$ denotes the falling factorial (with $\ff{x}{0}=1$), $G \sqcup H$ denotes disjoint union, and $G + H$ denotes complete join.

\begin{theorem}[Strict Schur-concavity and resolution of Conjecture~3.10]\label{thm:conj310}
Let $r \ge 1$ and $s_1, \dots, s_r \ge 0$ with $\sum_{i=1}^r s_i = n$.
\begin{enumerate}
\item[(a)] \emph{(Strict balancing inequality)} Whenever $s_{i_0} + 2 \le s_{i_1}$ for two indices $i_0, i_1 \in \{1,\dots,r\}$, replacing $(s_{i_0}, s_{i_1})$ by $(s_{i_0}+1, s_{i_1}-1)$ strictly increases the acyclic orientation count:
\[
\AO(K_{s_1,\dots,s_r}) < \AO(K_{s'_1,\dots,s'_r}).
\]
In particular, $\AO(K_{s_1,\dots,s_r})$ is strictly Schur-concave in $(s_1,\dots,s_r)$~\cite{marshall2011}.
\item[(b)] \emph{(Tur\'an maximality and uniqueness)} For every $r \ge 1$ and $n \ge 0$,
\[
\AO(K_{s_1,\dots,s_r}) \le \AO(\Turan_r(n)),
\]
with strict inequality whenever there exist $i_0, i_1$ with $s_{i_0} + 2 \le s_{i_1}$. Thus \textup{\nolinkurl{CompleteRPartiteTuranMaxConjecture}} holds unconditionally.
\item[(c)] \emph{(Failure of literal edge-concavity)} While part~(a) establishes the balancing monotonicity / Schur-concavity intended in Conjecture~3.10, literal discrete concavity in the edge count $m$ fails already for $r=2$ (for strictly bipartite graphs on $n=6$ vertices, $K_{1,5}, K_{2,4}, K_{3,3}$ have $(m,\AO) = (5,32), (8,146), (9,230)$ with increasing slopes $38 < 84$; with empty parts allowed, already on $n=4$ via $(0,1),(3,8),(4,14)$). For strictly $3$-partite graphs (all parts $\ge 1$), $n = 6$ is the smallest order with three distinct edge counts, and literal concavity fails immediately: $\AO(K_{1,1,4}) = 162$ ($m=9$), $\AO(K_{1,2,3}) = 330$ ($m=11$), and $\AO(K_{2,2,2}) = 426$ ($m=12$), giving average slopes $84 < 96$ (moreover, with empty parts permitted, $\AO$ is not even a single-valued function of $m$ at $m=9$, since $\AO(K_{0,3,3}) = 230 \ne 162$).
\end{enumerate}
\end{theorem}

The key obstacle to proving Conjecture~3.10 in~\cite{cameron2022} was that for $r \ge 3$ no single-sum Stirling-product formula analogous to $B_{n_1}^{(-n_2)}$ was available, and the conjectured join-monotonicity shortcut (Conjecture~3.11) turns out to be false. Instead, we bypass both obstacles via a direct bijective identity (Sections~\ref{sec:smirnov} and~\ref{sec:conj310}): fixing the remaining parts $R$ and letting the two distinguished parts have total size $N = a + b$, we decompose every Smirnov ordered partition into a \emph{slot frame} $F$ (an ordered monochromatic partition of $R$ together with a list of $N$ vertices distributed across the intervening slots) and a valid alternating $2$-coloring of the slot lists. Each maximal descending run of length $\ell$ inside a slot contributes $2$ choices if $\ell$ is even and splits its weight across $a$ and $b$ via a binomial coefficient over the odd runs. Multiplying by $a!\,b!$ turns the binomial coefficient into a symmetric product of falling factorials $\ff{a}{q(F)}\ff{b}{q(F)}$ with strictly positive coefficients independent of the split $(a,b)$.

\begin{theorem}[Disproof of Conjecture~3.11]\label{thm:conj311}
\textup{\nolinkurl{JoinMonotoneAcyclicOrientationConjecture}} is false. Specifically:
\begin{enumerate}
\item[(a)] \emph{(Infinite family)} For every integer $m \ge 3$, setting $G_1 = \overline{K_m}$, $G_2 = K_2$, and $H = K_1$ gives
\[
\AO(G_1) = 1 \le 2 = \AO(G_2), \qquad \text{yet}\qquad \AO(G_1 + H) = 2^m > 6 = \AO(G_2 + H).
\]
\item[(b)] \emph{(Same order and same edge count)} On $6$ vertices and $6$ edges each, $G_1 = K_{2,3} \sqcup K_1$ and $G_2 = (K_2 \sqcup \overline{K_3}) + K_1$ with $H = K_1$ satisfy
\[
\AO(G_1) = 46 < 48 = \AO(G_2), \qquad \text{yet}\qquad \AO(G_1 + H) = 660 > 648 = \AO(G_2 + H).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact values near $K_n$ and disproof of the Hanging Curtains Conjecture]\label{thm:hc}
For $n \ge 2$ we have $A_n(\binom{n}{2}) = n!$ and $A_n(\binom{n}{2}-1) = (n-1)(n-1)!$. For $n = 3$, $A_3(1) = 2$; for every $n \ge 4$,
\[
A_n\Bigl(\binom{n}{2}-2\Bigr) = (n^2 - 3n + 3)(n-2)!,
\]
uniquely achieved up to isomorphism by deleting two vertex-disjoint edges from $K_n$ (whereas deleting two adjacent edges yields $(n-2)(n-1)!$). Consequently, at the Tur\'an point $m = |E(\Turan_{n-1}(n))| = \binom{n}{2}-1$:
\begin{enumerate}
\item[(a)] For every $n \ge 4$, the discrete second forward difference of $A_n$ at $m$ is strictly positive:
\[
\bigl(A_n(m+1) - A_n(m)\bigr) - \bigl(A_n(m) - A_n(m-1)\bigr) = (n-2)! > 0,
\]
so $A_n$ is \emph{strictly convex}, rather than concave, at $\Turan_{n-1}(n)$.
\item[(b)] For $n = 3$, $A_3(1) = 2, A_3(2) = 4, A_3(3) = 6$, so the second difference is $0$. Thus the discrete strict concavity clause of the Hanging Curtains Conjecture fails for every $n \ge 3$, and \textup{\nolinkurl{HangingCurtainsConjecture}} is false.
\end{enumerate}
\end{theorem}

\begin{remark}
To place Theorem~\ref{thm:hc} accurately in the literature, the separate Tur\'an-maximality clause $A_n(|E(\Turan_r(n))|) = \AO(\Turan_r(n))$ was already proved throughout the matching-complement range $r \ge \lceil n/2 \rceil$ (equivalently $m \ge \binom{n}{2} - \lfloor n/2 \rfloor$) by Ayyer, Hathcock, and Tetali~\cite[Theorem~7.4 and Remark~7.5]{ayyer2022}, and recently pushed further to $r \ge \lceil 5n/12 \rceil$ ($n \ge 21$) by Khrulev~\cite{khrulev2026}, leaving $2 \le r < \lceil 5n/12 \rceil$ (along with small-$n$ low-$r$ cases) open. In the same December~2026 preprint~\cite{khrulev2026}, Khrulev also independently reported the elementary second-difference failure $\Delta_n(1) = (n-2)! > 0$ at $\Turan_{n-1}(n)$ and analyzed the sign of second differences across $1 \le k \le \lfloor 3n/4 \rfloor - 1$; Theorem~\ref{thm:hc} provides a self-contained elementary proof covering all $n \ge 3$ (including the $n=3$ boundary case) together with the first Lean~4 formal disproof of \texttt{HangingCurtainsConjecture} from~\cite{formalpapers2014}. Other work on acyclic orientations of complete multipartite graphs~\cite{blagoev2018,carballosa2025,sun2026,corcoran2026} studied recurrences, encoding algorithms, saddle-point asymptotics, and longest-path distributions without addressing Conjectures~3.10 or~3.11.
\end{remark}

\section{Smirnov partitions and descending runs}\label{sec:smirnov}

For a finite vertex set $V$ equipped with a coloring $\chi : V \to C$, let $G(\chi)$ be the complete multipartite graph on $V$ in which $u \sim v$ iff $\chi(u) \ne \chi(v)$. A \emph{Smirnov ordered partition} of $(V, \chi)$ is a finite list of nonempty pairwise disjoint subsets $(B_1, \dots, B_t)$ covering $V$ such that each $B_j$ is monochromatic under $\chi$ and consecutive blocks have distinct colors ($\chi(B_j) \ne \chi(B_{j+1})$ for $1 \le j < t$).

\begin{proposition}[Smirnov bijection]\label{prop:smirnov}
For every finite colored set $(V, \chi)$, the acyclic orientations of $G(\chi)$ are in canonical bijection with the Smirnov ordered partitions of $(V, \chi)$.
\end{proposition}

\begin{proof}
Given an acyclic orientation $\rho$ of $G(\chi)$, the set $B_1$ of sources (vertices of in-degree $0$) is nonempty because $\rho$ is acyclic and $V$ is finite (when $V \ne \emptyset$), and is an independent set of $G(\chi)$ hence monochromatic under $\chi$. Deleting $B_1$ and iterating produces a partition $(B_1,\dots,B_t)$ into nonempty monochromatic blocks. If $B_j$ and $B_{j+1}$ had the same color, no edge would join $B_j$ to $B_{j+1}$, so every vertex of $B_{j+1}$ would already have in-degree $0$ before $B_j$ was removed, contradicting maximality of $B_j$. Conversely, any Smirnov partition $(B_1,\dots,B_t)$ induces an acyclic orientation by directing every edge from $B_i$ to $B_j$ whenever $i < j$; the two maps are mutual inverses because the sources of the induced orientation are precisely the vertices of $B_1$ (every $v \in B_2$ has an in-neighbor in $B_1$ by the Smirnov condition, and inductively every $v \in B_j$ with $j \ge 2$ has an in-neighbor in $B_1 \cup \dots \cup B_{j-1}$).
\end{proof}

Next we analyze alternating $2$-colorings of finite lists over $\{0, \dots, N-1\}$. For a list $L = (x_1, \dots, x_m)$ of elements of $\mathrm{Fin}\,N$ and a Boolean list $c = (c_1, \dots, c_m) \in \{\mathsf{false}, \mathsf{true}\}^m$, we call $c$ a \emph{valid alternating coloring} of $L$ if $x_{i+1} < x_i \implies c_i \ne c_{i+1}$ for all $1 \le i < m$. Partition $L$ greedily from the left into maximal strictly descending runs of lengths $\mathrm{descRuns}(L) = (\ell_1, \dots, \ell_d)$ with $\ell_j \ge 1$ and $\sum_{j=1}^d \ell_j = m$. For any list of run lengths $\mathbf{r} = (\ell_1, \dots, \ell_d)$, let
\[
e(\mathbf{r}) = \#\{j : \ell_j \text{ even}\}, \qquad p(\mathbf{r}) = \#\{j : \ell_j \text{ odd}\}, \qquad q(\mathbf{r}) = \sum_{j=1}^d \lfloor \ell_j / 2 \rfloor,
\]
so that $p(\mathbf{r}) + 2 q(\mathbf{r}) = \sum_{j=1}^d \ell_j$.

\begin{lemma}[Descending-run counting and falling-factorial identity]\label{lem:runcount}
Let $L$ be a list of length $m$ over $\mathrm{Fin}\,N$, let $\mathbf{r} = \mathrm{descRuns}(L)$, and let $a \ge 0$.
\begin{enumerate}
\item[(a)] The number of valid alternating colorings of $L$ having exactly $a$ entries equal to $\mathsf{false}$ is
\[
\mathrm{runCount}(\mathbf{r}, a) = 2^{e(\mathbf{r})} \binom{p(\mathbf{r})}{a - q(\mathbf{r})}
\]
(interpreted as $0$ when $a < q(\mathbf{r})$ or $a - q(\mathbf{r}) > p(\mathbf{r})$).
\item[(b)] Whenever $a, b \ge 0$ satisfy $a + b = \sum_{j=1}^d \ell_j$,
\[
a!\,b!\,\mathrm{runCount}(\mathbf{r}, a) = 2^{e(\mathbf{r})}\,p(\mathbf{r})!\,\ff{a}{q(\mathbf{r})}\,\ff{b}{q(\mathbf{r})}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Within a maximal strictly descending run of length $\ell$, the condition $x_{i+1} < x_i \implies c_i \ne c_{i+1}$ forces colors to alternate completely, leaving exactly two valid colorings determined by the initial color. Between consecutive runs we have $x_{\mathrm{end}} \le x_{\mathrm{start}}$, which imposes no constraint. Thus the runs are colored independently: each even run of length $2k$ has $2$ valid colorings, both contributing $k = \lfloor \ell/2 \rfloor$ entries of color $\mathsf{false}$; each odd run of length $2k+1$ has $1$ coloring contributing $k$ entries of $\mathsf{false}$ and $1$ coloring contributing $k+1$ entries of $\mathsf{false}$. Summing the fixed baseline $q(\mathbf{r})$ and choosing $a - q(\mathbf{r})$ of the $p(\mathbf{r})$ odd runs to take the larger count yields $2^{e(\mathbf{r})} \binom{p(\mathbf{r})}{a - q(\mathbf{r})}$.

(b) Write $e = e(\mathbf{r})$, $p = p(\mathbf{r})$, $q = q(\mathbf{r})$, so $p + 2q = a + b$. If $q > a$ or $q > b$, then either $a < q$ or $a - q = p + q - b > p$, so both sides vanish. Otherwise $a \ge q$ and $b \ge q$, giving $a - q + b - q = p$, and therefore
\[
a!\,b!\,\binom{p}{a - q} = a!\,b!\,\frac{p!}{(a - q)!\,(b - q)!} = p!\,\frac{a!}{(a-q)!}\,\frac{b!}{(b-q)!} = p!\,\ff{a}{q}\,\ff{b}{q}.
\]
Multiplying both sides by $2^e$ completes the proof.
\end{proof}

\section{Slot-frame bijection and proof of Conjecture~3.10}\label{sec:conj310}

Fix nonnegative integers $a, b$ with $N = a + b$, and a finite colored set $(R, \chi_R)$ representing all remaining parts of a complete multipartite graph. For any Boolean coloring $\beta : \mathrm{Fin}\,N \to \{\mathsf{false}, \mathsf{true}\}$ having $a$ vertices of color $\mathsf{false}$ and $b$ vertices of color $\mathsf{true}$, let $\chi_\beta : \mathrm{Fin}\,N \sqcup R \to \{\mathsf{false}, \mathsf{true}\} \sqcup C_R$ be the combined coloring. All $\binom{N}{a}$ choices of $\beta$ yield isomorphic graphs $G(\chi_\beta) \cong K_{a,b,R}$, so
\begin{equation}\label{eq:double-count}
\binom{a+b}{a}\,\AO(K_{a,b,R}) = \#\bigl\{(\beta, P) : |\beta^{-1}(\mathsf{false})| = a,\; P \in \mathrm{Smirnov}(\chi_\beta)\bigr\}.
\end{equation}

We now biject the pairs $(\beta, P)$ on the right-hand side of~\eqref{eq:double-count} onto pairs $(F, \mathbf{c})$ where $F$ is a \emph{slot frame} independent of the split $(a,b)$ and $\mathbf{c}$ is a valid alternating coloring of the slots of $F$.

Formally, a \emph{slot frame} $F \in \mathrm{SlotFrame}(\chi_R, N)$ consists of:
\begin{enumerate}
\item a list $\mathbf{T} = (T_1, \dots, T_k)$ of nonempty pairwise disjoint monochromatic subsets covering $R$ (consecutive $T_i, T_{i+1}$ \emph{may} share the same $C_R$-color); and
\item a list of $k+1$ vertex lists $\mathbf{S} = (L_0, L_1, \dots, L_k)$ over $\mathrm{Fin}\,N$ whose concatenation is a permutation of $\mathrm{Fin}\,N$, such that whenever $T_i$ and $T_{i+1}$ have the same $C_R$-color ($1 \le i < k$), the intervening slot $L_i$ is nonempty.
\end{enumerate}
Let $\mathbf{r}(F)$ be the concatenation of $\mathrm{descRuns}(L_j)$ over $0 \le j \le k$, and write $e(F) = e(\mathbf{r}(F))$, $p(F) = p(\mathbf{r}(F))$, and $q(F) = q(\mathbf{r}(F))$.

\begin{proposition}[Single-slot and slot-frame bijections]\label{prop:slotframe}
\leavevmode
\begin{enumerate}
\item[(a)] For each slot, a sequence of nonempty pairwise disjoint subsets of $\mathrm{Fin}\,N$ colored alternately in $\{\mathsf{false}, \mathsf{true}\}$ is in bijection with pairs $(L, c)$ where $L$ is a duplicate-free list over $\mathrm{Fin}\,N$ and $c$ is a valid alternating coloring of $L$: sort each monochromatic block in strictly increasing order and concatenate the blocks to form $L$, recording each element's block color in $c$. Conversely, partition $(L, c)$ into maximal constant-color runs, which are strictly increasing by validity of $c$.
\item[(b)] Applying (a) to each of the $k+1$ slots between consecutive $R$-blocks in a Smirnov partition $P$ yields a bijection between $\{(\beta, P) : |\beta^{-1}(\mathsf{false})| = a,\; P \in \mathrm{Smirnov}(\chi_\beta)\}$ and $\{(F, \mathbf{c}) : F \in \mathrm{SlotFrame}(\chi_R, a+b),\; \mathbf{c} \text{ valid alternating coloring of } F\text{'s slots with } a \text{ entries } \mathsf{false}\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $B_1, \dots, B_s$ are nonempty disjoint subsets of $\mathrm{Fin}\,N$ with alternating colors, sorting each $B_j$ increasingly produces a duplicate-free list $L$ and coloring $c$ whose constant-color runs are precisely the sorted blocks; within each block adjacent elements increase ($x_i < x_{i+1}$), so every descent $x_{i+1} < x_i$ must cross a block boundary where the color flips, proving $c$ is valid. Conversely, given a duplicate-free list $L$ and a valid alternating coloring $c$, any two consecutive elements in the same maximal constant-color run have equal color and are distinct, hence cannot satisfy $x_{i+1} < x_i$, so they satisfy $x_i < x_{i+1}$. Thus each constant-color run is strictly increasing (uniquely determined by its underlying set), and consecutive runs have opposite colors. The two maps are mutual inverses.

(b) In any Smirnov partition $P$ of $\chi_\beta$, splitting $P$ at the blocks contained in $R$ produces the $R$-blocks $(T_1, \dots, T_k)$ together with $k+1$ alternating sequences of Boolean-colored blocks in the slots $0, \dots, k$. The Smirnov condition between $R$-blocks says precisely that whenever $T_i$ and $T_{i+1}$ share the same $C_R$-color, at least one Boolean block lies between them, i.e., slot $L_i$ is nonempty. Applying (a) slot-by-slot converts the Boolean block sequences into $(L_0, \dots, L_k)$ and valid colorings $(c_0, \dots, c_k)$ whose union recovers $\beta$ with $|\beta^{-1}(\mathsf{false})| = a$. Interleaving the recovered Boolean blocks back around $(T_1,\dots,T_k)$ is the exact two-sided inverse.
\end{proof}

\begin{theorem}[Falling-factorial expansion]\label{thm:ff-expansion}
For all $a, b \ge 0$ and every finite colored set $(R, \chi_R)$,
\[
(a+b)!\,\AO(K_{a,b,R}) = \sum_{F \in \mathrm{SlotFrame}(\chi_R, a+b)} 2^{e(F)}\,p(F)!\,\ff{a}{q(F)}\,\ff{b}{q(F)}.
\]
\end{theorem}

\begin{proof}
Combining~\eqref{eq:double-count}, Proposition~\ref{prop:slotframe}(b), and Lemma~\ref{lem:runcount}(a) across the independent slots of each frame $F$ yields
\[
\binom{a+b}{a}\,\AO(K_{a,b,R}) = \sum_{F \in \mathrm{SlotFrame}(\chi_R, a+b)} \mathrm{runCount}(\mathbf{r}(F), a).
\]
Multiplying both sides by $a!\,b!$ gives $(a+b)!\,\AO(K_{a,b,R})$ on the left and applies Lemma~\ref{lem:runcount}(b) to every summand on the right, since the total length of $\mathbf{r}(F)$ is $\sum_j |L_j| = a+b$.
\end{proof}

\begin{lemma}[Falling-factorial balancing]\label{lem:ff-balance}
For integers $a, b \ge 0$ with $a + 2 \le b$ and every $q \ge 0$,
\[
\ff{a}{q}\ff{b}{q} \le \ff{a+1}{q}\ff{b-1}{q},
\]
with strict inequality when $q = 1$: $ab < (a+1)(b-1)$.
\end{lemma}

\begin{proof}
For each $0 \le j < q$, if $j \le a$ then $(a-j)(b-j) < (a+1-j)(b-1-j)$ because $(a+1-j)(b-1-j) - (a-j)(b-j) = b - a - 1 \ge 1$; if $j > a$ then $\ff{a}{q} = 0$. Multiplying over $j = 0, \dots, q-1$ gives the weak inequality, and $q = 1$ gives $(a+1)(b-1) - ab = b - a - 1 \ge 1 > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conj310}]
(a) Fix $i_0 \ne i_1$ with $a = s_{i_0}$, $b = s_{i_1}$, $a + 2 \le b$, and let $(R, \chi_R)$ be the disjoint union of the remaining $r-2$ parts. By Theorem~\ref{thm:ff-expansion}, both $(a+b)!\,\AO(K_{s_1,\dots,s_r})$ and $(a+b)!\,\AO(K_{s'_1,\dots,s'_r})$ are sums over the \emph{same} finite set $\mathrm{SlotFrame}(\chi_R, a+b)$ with the same positive weights $2^{e(F)}\,p(F)! > 0$. By Lemma~\ref{lem:ff-balance}, every summand satisfies weak inequality. To obtain strict inequality it suffices to exhibit one frame $F_0 \in \mathrm{SlotFrame}(\chi_R, a+b)$ with $q(F_0) = 1$. Since $N = a + b \ge 2$, choose any Smirnov partition $(T_1, \dots, T_k)$ of $(R, \chi_R)$ (for instance, from any linear ordering of $R$ via Proposition~\ref{prop:smirnov}); consecutive $T_i, T_{i+1}$ already have distinct $C_R$-colors, so no inner slot is required to be nonempty. Place all $N$ vertices into slot $L_0 = (1, 0, 2, 3, \dots, N-1)$ and leave slots $L_1, \dots, L_k$ empty. Then $\mathrm{descRuns}(L_0) = (2, 1, \dots, 1)$ has one run of length $2$ and $N-2$ runs of length $1$, so $q(F_0) = \lfloor 2/2 \rfloor + 0 = 1$. By Lemma~\ref{lem:ff-balance} this term increases strictly, proving $\AO(K_{s_1,\dots,s_r}) < \AO(K_{s'_1,\dots,s'_r})$.

(b) Define the quadratic potential $\Phi(s) = \sum_{i=1}^r s_i^2$. A balancing step $(a,b) \mapsto (a+1,b-1)$ with $a+2 \le b$ strictly decreases $\Phi$ by $2(b-a-1) > 0$. By strong induction on $\Phi(s)$, every vector $s$ with $\sum_i s_i = n$ reaches a balanced vector satisfying $|s_i - s_j| \le 1$ for all $i, j$ without decreasing $\AO$, and strictly increases $\AO$ if $s$ is unbalanced. Any balanced vector has $n \bmod r$ parts of size $\lfloor n/r \rfloor + 1$ and $r - (n \bmod r)$ parts of size $\lfloor n/r \rfloor$, so its complete $r$-partite graph is isomorphic to $\Turan_r(n)$.

(c) For $r = 2$, $\AO(K_{1,5}) = 2^5 = 32$ ($m=5$), $\AO(K_{2,4}) = 2\cdot 3^4 - 2^4 = 146$ ($m=8$), and $\AO(K_{3,3}) = 230$ ($m=9$) give $(230-146)/(9-8) = 84 > 38 = (146-32)/(8-5)$. For $r = 3$, using the exact formulas of Section~\ref{sec:conj311} below (Table~\ref{tab:multipartite}), we compute on $n = 6$ vertices:
\begin{itemize}
\item $K_{1,1,4} \cong K_2 + \overline{K_4}$, giving $\AO(K_{1,1,4}) = 2!\cdot 3^4 = 162$ ($m = 9$ edges);
\item $K_{1,2,3} \cong K_1 + K_{2,3}$, giving $\AO(K_{1,2,3}) = 3!\cdot 4^3 - 2!\cdot 3^3 = 384 - 54 = 330$ ($m = 11$ edges);
\item $K_{2,2,2}$ is obtained from $K_2 + K_{2,2}$ (which by~\eqref{eq:join-k2b} has $\AO = 4!\cdot 5^2 - 3!\cdot 4^2 = 600 - 96 = 504$) by deleting the single edge $e$ of $K_2$, and contracting $e$ yields $K_1 + K_{2,2}$ (which by~\eqref{eq:join-k2b} has $\AO = 3!\cdot 4^2 - 2!\cdot 3^2 = 96 - 18 = 78$), whence deletion--contraction gives $\AO(K_{2,2,2}) = 504 - 78 = 426$ ($m = 12$ edges).
\end{itemize}
Thus $(426 - 330)/(12 - 11) = 96 > 84 = (330 - 162)/(11 - 9)$, while $\AO(K_{0,3,3}) = 230 \ne 162 = \AO(K_{1,1,4})$ both have $m = 9$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact acyclic orientation counts for complete multipartite graphs illustrating Theorem~\ref{thm:conj310} (strict Schur-concavity and $r=3$ edge non-concavity).}
\label{tab:multipartite}
\begin{tabular}{@{}lccclcc@{}}
\toprule
Graph ($n=6, r=3$) & $m$ & $\AO(G)$ & \qquad & Graph ($n=7, r=3$) & $m$ & $\AO(G)$ \\
\midrule
$K_{0,3,3}$ & $9$  & $230$ & & $K_{1,1,5}$ & $11$ & $486$  \\
$K_{1,1,4}$ & $9$  & $162$ & & $K_{1,2,4}$ & $14$ & $1374$ \\
$K_{1,2,3}$ & $11$ & $330$ & & $K_{1,3,3}$ & $15$ & $1902$ \\
$K_{2,2,2} = \Turan_3(6)$ & $12$ & $426$ & & $K_{2,2,3} = \Turan_3(7)$ & $16$ & $2286$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Disproof of Conjecture~3.11}\label{sec:conj311}

We record four elementary exact identities for $\AO(G)$, each proved directly from the definition in Lean~4 without invoking chromatic polynomials:
\begin{enumerate}
\item $\AO(\overline{K_m}) = 1$, $\AO(K_n) = n!$, and $\AO(G \sqcup H) = \AO(G)\,\AO(H)$.
\item \emph{(Simplicial vertex)} If $v \in V(G)$ has neighborhood $N(v)$ forming a clique of size $d$, then $\AO(G) = (d+1)\,\AO(G - v)$, because in any acyclic orientation of $G - v$ the clique $N(v)$ is linearly ordered, and $v$ may be inserted into any of the $d+1$ gaps in that linear order.
\item \emph{(Deletion--contraction)} For every edge $e = uv \in E(G)$, $\AO(G) = \AO(G - e) + \AO(G / e)$: an acyclic orientation of $G - e$ extends in $2$ ways across $e$ precisely when neither directed path $u \rightsquigarrow v$ nor $v \rightsquigarrow u$ exists in $G - e$, and those orientations biject with $\AO(G / e)$; otherwise it extends in exactly $1$ way.
\item \emph{(Clique joins)} Applying the simplicial-vertex rule $b$ times to $K_k + (H \sqcup \overline{K_b})$ gives
\begin{equation}\label{eq:join-simplicial}
\AO\bigl(K_k + (H \sqcup \overline{K_b})\bigr) = (k+1)^b\,\AO(K_k + H),
\end{equation}
and in particular $\AO(K_k + \overline{K_b}) = k!\,(k+1)^b$. Deleting one edge inside $K_{k+2}$ from $K_{k+2} + \overline{K_b}$ yields $K_k + K_{2,b}$, while contracting that edge yields $K_{k+1} + \overline{K_b}$, so deletion--contraction gives
\begin{equation}\label{eq:join-k2b}
\AO(K_k + K_{2,b}) = (k+2)!\,(k+3)^b - (k+1)!\,(k+2)^b.
\end{equation}
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:conj311}]
(a) For every $m \ge 3$, $\AO(\overline{K_m}) = 1 \le 2 = \AO(K_2)$. Joining with $H = K_1$ gives $\overline{K_m} + K_1 \cong K_1 + \overline{K_m}$ and $K_2 + K_1 \cong K_3$, so by~\eqref{eq:join-simplicial}
\[
\AO(\overline{K_m} + K_1) = 1!\cdot 2^m = 2^m \ge 8 > 6 = 3! = \AO(K_2 + K_1).
\]

(b) Let $G_1 = K_{2,3} \sqcup K_1$ and $G_2 = K_1 + (K_2 \sqcup \overline{K_3})$, both having $6$ vertices and $6$ edges, and let $H = K_1$. Applying~\eqref{eq:join-simplicial} and~\eqref{eq:join-k2b}:
\begin{align*}
\AO(G_1) &= \AO(K_{2,3}) \cdot \AO(K_1) = 2!\cdot 3^3 - 1!\cdot 2^3 = 54 - 8 = 46, \\
\AO(G_2) &= 2^3\,\AO(K_1 + K_2) = 8 \cdot 3! = 48, \\
\AO(G_1 + K_1) &= \AO\bigl(K_1 + (K_{2,3} \sqcup K_1)\bigr) = 2^1\,\AO(K_1 + K_{2,3}) = 2\bigl(3!\cdot 4^3 - 2!\cdot 3^3\bigr) = 2(384 - 54) = 660, \\
\AO(G_2 + K_1) &= \AO\bigl(K_2 + (K_2 \sqcup \overline{K_3})\bigr) = 3^3\,\AO(K_2 + K_2) = 27 \cdot 4! = 648.
\end{align*}
Hence $\AO(G_1) = 46 < 48 = \AO(G_2)$ while $\AO(G_1 + K_1) = 660 > 648 = \AO(G_2 + K_1)$.
\end{proof}

\section{Exact values near \texorpdfstring{$K_n$}{Kn} and disproof of Hanging Curtains}\label{sec:hc}

\begin{lemma}[Deleting one or two edges from $K_n$]\label{lem:kn-del}
Let $K_n$ be the complete graph on $n$ vertices.
\begin{enumerate}
\item[(a)] For $n \ge 2$ and any edge $e$ of $K_n$, $\AO(K_n - e) = (n-1)(n-1)!$.
\item[(b)] For $n \ge 3$ and any two adjacent edges $e_1, e_2$ of $K_n$, $\AO(K_n - e_1 - e_2) = (n-2)(n-1)!$.
\item[(c)] For $n \ge 4$ and any two vertex-disjoint edges $e_1, e_2$ of $K_n$, $\AO(K_n - e_1 - e_2) = (n^2 - 3n + 3)(n-2)!$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Contracting $e$ in $K_n$ yields $K_{n-1}$, so deletion--contraction gives $\AO(K_n - e) = n! - (n-1)! = (n-1)(n-1)!$.

(b) Let $e_1 = uv$ and $e_2 = uw$ with $u, v, w$ distinct, and set $G_1 = K_n - uv$. Contracting $uw$ in $G_1$ merges $u$ and $w$ into a single vertex adjacent to every other vertex (including $v$, via the surviving edge $vw$), so $G_1 / uw \cong K_{n-1}$. Hence by (a) and deletion--contraction,
\[
\AO(G_1 - uw) = \AO(G_1) - \AO(K_{n-1}) = (n-1)(n-1)! - (n-1)! = (n-2)(n-1)!.
\]

(c) Let $e_1 = u_1 v_1$ and $e_2 = u_2 v_2$ be vertex-disjoint, and set $G_1 = K_n - u_1 v_1$. Contracting $u_2 v_2$ in $G_1$ leaves the single non-edge $u_1 v_1$ untouched while keeping all other pairs adjacent, so $G_1 / u_2 v_2 \cong K_{n-1} - e'$. By (a) and deletion--contraction,
\begin{align*}
\AO(G_1 - u_2 v_2) &= \AO(G_1) - \AO(K_{n-1} - e') = (n-1)(n-1)! - (n-2)(n-2)! \\
&= \bigl((n-1)^2 - (n-2)\bigr)(n-2)! = (n^2 - 3n + 3)(n-2)!. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hc}]
The unique $n$-vertex graph with $\binom{n}{2}$ edges is $K_n$, and up to isomorphism the unique $n$-vertex graph with $\binom{n}{2}-1$ edges is $K_n - e \cong \Turan_{n-1}(n)$. By Lemma~\ref{lem:kn-del}(a), $A_n(\binom{n}{2}) = n!$ and $A_n(\binom{n}{2}-1) = (n-1)(n-1)!$ for all $n \ge 2$. Every $n$-vertex graph with $\binom{n}{2}-2$ edges is obtained from $K_n$ by deleting two distinct edges, which are either adjacent or vertex-disjoint. For $n = 3$ only the adjacent case exists, giving $A_3(1) = 1 \cdot 2! = 2$ by Lemma~\ref{lem:kn-del}(b). For $n \ge 4$ both cases exist, and by Lemma~\ref{lem:kn-del}(b)--(c),
\[
(n^2 - 3n + 3)(n-2)! - (n-2)(n-1)! = \bigl((n^2 - 3n + 3) - (n^2 - 3n + 2)\bigr)(n-2)! = (n-2)! > 0,
\]
so $A_n(\binom{n}{2}-2) = (n^2 - 3n + 3)(n-2)!$ (Table~\ref{tab:hc}). At $m = |E(\Turan_{n-1}(n))| = \binom{n}{2}-1$:
\begin{itemize}
\item For $n \ge 4$, the right slope is $A_n(m+1) - A_n(m) = n! - (n-1)(n-1)! = (n-1)!$ and the left slope is
\[
A_n(m) - A_n(m-1) = (n-1)(n-1)! - (n^2 - 3n + 3)(n-2)! = (n-2)(n-2)!,
\]
so the discrete second forward difference is
\[
(n-1)! - (n-2)(n-2)! = \bigl((n-1) - (n-2)\bigr)(n-2)! = (n-2)! > 0.
\]
\item For $n = 3$, $m = 2$, $A_3(3) - A_3(2) = 6 - 4 = 2 = 4 - 2 = A_3(2) - A_3(1)$, violating strict concavity. \qedhere
\end{itemize}
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact values of $A_n(m)$ around the Tur\'an point $m_T = |E(\Turan_{n-1}(n))| = \binom{n}{2}-1$ (Theorem~\ref{thm:hc}). For every $n \ge 4$, the second forward difference $\Delta^2 = (A_n(m_T+1)-A_n(m_T)) - (A_n(m_T)-A_n(m_T-1))$ equals $(n-2)! > 0$.}
\label{tab:hc}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $m_T$ & $A_n(m_T-1)$ & $A_n(m_T)$ & $A_n(m_T+1)$ & Left slope & Right slope & $\Delta^2$ \\
\midrule
$3$ & $2$  & $2$      & $4$      & $6$      & $2$     & $2$     & $0$   \\
$4$ & $5$  & $14$     & $18$     & $24$     & $4$     & $6$     & $2$   \\
$5$ & $9$  & $78$     & $96$     & $120$    & $18$    & $24$    & $6$   \\
$6$ & $14$ & $504$    & $600$    & $720$    & $96$    & $120$   & $24$  \\
$7$ & $20$ & $3{,}720$  & $4{,}320$  & $5{,}040$  & $600$   & $720$   & $120$ \\
$8$ & $27$ & $30{,}960$ & $35{,}280$ & $40{,}320$ & $4{,}320$ & $5{,}040$ & $720$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4 formalization}\label{sec:lean}

All definitions, lemmas, propositions, and theorems in this paper are formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0) in the self-contained file \nolinkurl{Proofs/MultipartiteAcyclicOrientations.lean} (6,237 lines, zero proof or linter warnings; Lean~v4.36.0 prints only standard module-system import notices) at commit \nolinkurl{9c8983d195bc1ce152fdb0fdbcfb9ced2392fba1} of \url{https://github.com/wray-lee/oeis-conjectures-lean}. The three conjecture predicates \nolinkurl{CompleteRPartiteTuranMaxConjecture}, \nolinkurl{JoinMonotoneAcyclicOrientationConjecture}, and \nolinkurl{HangingCurtainsConjecture} match \nolinkurl{google-deepmind/formal-papers-2014} (\nolinkurl{arxiv/1412.3685/Papers/arxiv_1412_3685/ExtremalConjecture.lean}) verbatim, using Mathlib's \texttt{completeMultipartiteGraph} and \texttt{turanGraph}. In particular, \nolinkurl{join_monotone_same_order_edge_counterexample} formally verifies both the vertex counts ($6$) and the edge counts ($\mathrm{Nat.card}\,G_i.\mathrm{edgeSet} = 6$). The companion file \nolinkurl{Proofs/Check/MultipartiteAcyclicOrientations.lean} prints the axiom dependencies for all 30 exported declarations in Table~\ref{tab:lean}, confirming that every result uses only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no custom axioms, and no \texttt{native\_decide}.

\begin{table}[htbp]
\centering
\caption{Correspondence between paper results and verified Lean~4 declarations in \texttt{MultipartiteAO} (all 30 checked in \texttt{Proofs/Check/MultipartiteAcyclicOrientations.lean}).}
\label{tab:lean}
{\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Paper statement & Lean~4 declaration(s) in \texttt{MultipartiteAO} \\
\midrule
Proposition~\ref{prop:smirnov} & \texttt{acyclicOrientationEquivSmirnov} \\
Lemma~\ref{lem:runcount} & \texttt{runCount\_eq\_closed}, \texttt{card\_validAltColWith}, \texttt{factorial\_mul\_runCount} \\
Proposition~\ref{prop:slotframe} & \texttt{card\_validSlotCols}, \texttt{smirnovPairEquivSlotFrame} \\
Theorem~\ref{thm:ff-expansion} & \texttt{factorial\_mul\_acyclicOrientationCount\_eq\_sum} \\
Lemma~\ref{lem:ff-balance} & \texttt{descFactorial\_balance\_le}, \texttt{descFactorial\_balance\_lt\_one} \\
Theorem~\ref{thm:conj310}(a) & \texttt{acyclicOrientationCount\_balance\_strict\_succ}, \texttt{completeMultipartiteGraph\_balance\_strict} \\
Theorem~\ref{thm:conj310}(b) & \texttt{completeMultipartiteGraph\_le\_turanGraph}, \texttt{completeRPartiteTuranMaxConjecture\_true}, \\
 & \texttt{completeMultipartiteGraph\_lt\_turanGraph\_of\_unbalanced} \\
Theorem~\ref{thm:conj310}(c) & \texttt{tripartite\_n6\_exact\_counts\_and\_nonconcavity} \\
Section~\ref{sec:conj311} identities & \texttt{acyclicOrientationCount\_deletion\_contraction}, \texttt{acyclicOrientationCount\_join\_top\_bot} \\
Theorem~\ref{thm:conj311}(a) & \texttt{join\_monotone\_counterexample\_family}, \texttt{not\_joinMonotoneAcyclicOrientationConjecture} \\
Theorem~\ref{thm:conj311}(b) & \texttt{join\_monotone\_same\_order\_edge\_counterexample} \\
Lemma~\ref{lem:kn-del} & \texttt{acyclicOrientationCount\_top\_deleteEdge}, \texttt{acyclicOrientationCount\_top\_deleteTwoEdges\_adj}, \\
 & \texttt{acyclicOrientationCount\_top\_deleteTwoEdges\_disj} \\
Theorem~\ref{thm:hc} (values) & \texttt{maxAcyclicOrientationCount\_top}, \texttt{maxAcyclicOrientationCount\_sub\_one}, \\
 & \texttt{maxAcyclicOrientationCount\_sub\_two}, \texttt{maxAcyclicOrientationCount\_three\_one} \\
Theorem~\ref{thm:hc}(a)--(b) & \texttt{hangingCurtains\_strict\_convex\_at\_pred}, \texttt{hangingCurtains\_fails\_all\_ge\_three}, \\
 & \texttt{not\_hangingCurtainsConjecture} \\
\bottomrule
\end{tabular}}
\end{table}

\section*{Acknowledgments}

The proofs, Lean~4 formalization, and manuscript text were primarily generated with Claude, Gemini, and other AI models under the direction of Yufeng Liu, who assumes responsibility for the release and claims no human authorship. All mathematical statements and proofs were mechanically checked by the Lean~4 kernel.

\end{document}